\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=1.05in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Recurrence coefficients for partially directed self-avoiding walks},pdfauthor={PeiFeng Zeng}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\ind}{\mathbf 1}
\newcommand{\CNR}{\mathrm{CNR}}
\title{Recurrence coefficients for partially directed self-avoiding walks}
\author{PeiFeng Zeng\\[1pt]\small Hunan University of Technology\\[-1pt]\footnotesize\href{https://orcid.org/0009-0005-4672-9619}{ORCID: 0009-0005-4672-9619}\quad\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}
\date{}
\begin{document}
\maketitle
\vspace{-2.6em}
\begin{abstract}
We count self-avoiding walks from $(0,0)$ to $(n,m)$ in the enclosing rectangle, with steps up, left and right. We determine the full recurrence table sought by Belbachir et al. and prove their seven conjectured families of coefficients. By recording both the number $w$ of left steps and the number $h$ of maximal left runs, we express each coefficient with positive left-step lag as a signed product of three binomial coefficients. For fixed $n$, we consider homogeneous linear recurrences with constant rational coefficients and finitely many nonnegative lags. The same recurrence must hold in every column $(w,h)$ of the zero-extended table, including identically zero columns, for all heights $m\ge M(w,h)$. The minimum orders in height, left steps and left runs are $n+1$, $n$ and $n$, respectively, attained simultaneously.
\end{abstract}

\section{The coefficient problem}
Fix an integer $n\ge1$ and put $N=n+1$. In $[0,n]\times[0,m]$, with $m$ a nonnegative integer, take unit steps up, left or right from $(0,0)$ to $(n,m)$ without revisiting a vertex. Write $a_n(m,w,h)$ for the number of such walks with $w$ left steps in $h$ maximal runs of consecutive left steps. Put
\[
 P_m(q,u)=\sum_{w,h\ge0}a_n(m,w,h)q^wu^h,\qquad
 F_n(z,q,u)=\sum_{m\ge0}P_m(q,u)z^m.
\]
Belbachir, Major, N\'emeth and Szalay~\cite[Theorem 2.2]{BMNS} group walks by the number of left runs (their $k$, our $h$). Their separate recurrence~\cite[Theorem 2.4, eq.~(4)]{BMNS} tracks the position of the last up step but not the run count. For the totals at fixed $n,m,w$, they observed seven coefficient patterns at small widths and asked for a rule for the full table~\cite[\S4.1]{BMNS}. Retaining the run count separates an alternating sum into single products. We treat only this restricted model, not general planar self-avoiding walks.

\begin{theorem}\label{coeff}
In $\Z[q,u][[z]]$ we have $F_n=1/D_n$ for a polynomial $D_n$. Write $C_{i,j,k}=[q^iz^ju^k]D_n$, so the first index counts left steps and the second counts height. Then $C_{0,j,0}=(-1)^j\binom Nj$ for $0\le j\le N$, and
\begin{equation}\label{prod}
 C_{i,j,k}=(-1)^{j+k}\binom{j-1}{k}\binom{i-1}{k-1}\binom{N-i}{j-k}
\end{equation}
for $1\le i\le n$, $2\le j\le N$ and $1\le k\le\min(i,j-1)$. All other coefficients vanish. A binomial coefficient is zero if its lower index lies outside the interval from zero to its upper index.
\end{theorem}

Set $a_n(m,w,h)=0$ if any index is negative. The initial row is $a_n(0,w,h)=\ind_{w=h=0}$. Since the only term of height zero in $D_n$ is $1$, for every $m\ge1$ and $w,h\ge0$ we have
\begin{equation}\label{rec}
 a_n(m,w,h)=-\sum_{j=1}^N\sum_{i,k\ge0}C_{i,j,k}\,a_n(m-j,w-i,h-k).
\end{equation}
Thus one initial row suffices, even at heights below the order of the recurrence.

\begin{proof}[Proof of Theorem~\ref{coeff}]
Record the horizontal coordinates $x_1,\ldots,x_m$ of the up steps, as in \cite[Proposition 2.1]{BMNS}. A horizontal reversal on one level would revisit a vertex. Conversely, joining the prescribed positions monotonically on each level, including the first and last, gives a unique walk for every word on $\{0,\ldots,n\}$. The empty word gives the straight walk to the right. Neither outer level contributes left steps. A descent $x_s>x_{s+1}$ gives one run of length $x_s-x_{s+1}$; consecutive descents give separate runs because an up step intervenes. In particular,
\[
 P_0=1,\quad P_1=N,\quad P_2=\binom{n+2}{2}+u\sum_{i=1}^n(N-i)q^i,\qquad
 P_m(0,u)=\binom{n+m}{n},\quad P_m(1,1)=N^m,
\]
where the specialization at $q=0$ counts weakly increasing words.

At every descent of size $d$ expand $uq^d=1+(uq^d-1)$, marking the edge for the second summand. Cut at each unmarked edge. The resulting blocks are strictly decreasing, with singletons allowed. Conversely, in any sequence of such blocks mark precisely the internal edges: a descent across a cut is allowed but unmarked. This is the length-two case of the multivariate Goulden--Jackson cluster method~\cite[pp.~11--12]{NZ}. The series for one block is
\[
 B=\sum_{j=1}^{N}z^j\sum_{n\ge x_1>\cdots>x_j\ge0}
       \prod_{s=1}^{j-1}(uq^{x_s-x_{s+1}}-1).
\]
Since $B$ has zero constant term in $z$, we get $F_n=\sum_{r\ge0}B^r=(1-B)^{-1}$.

In $D_n=1-B$, choosing only $-1$ in a block of length $j$ gives $(-1)^j\binom Nj$: its letters determine their order. Otherwise choose $k$ of the $j-1$ gaps for the positive terms. Their lengths form a composition of $i$ into $k$ positive parts. The other $j-1-k$ positive gaps and the two nonnegative margins $n-x_1,x_j$ sum to $n-i$. Subtracting one from each remaining gap leaves $n-i-(j-1-k)$ to distribute among $j+1-k$ slots, in $\binom{N-i}{j-k}$ ways. These data recover the block uniquely. The sign is $-(-1)^{j-1-k}=(-1)^{j+k}$, proving~\eqref{prod}. Equation~\eqref{rec} follows by multiplying by $D_n$.
\end{proof}

\section{The seven families}
Set $A(m,w)=\sum_h a_n(m,w,h)=T^{(w)}_{n,m}$ in the notation of~\cite{BMNS}. At $u=1$ the full table is $C_{0,j}=(-1)^j\binom Nj$ for $0\le j\le N$ and
\begin{equation}\label{plain}
 C_{i,j}=\sum_{k=1}^{\min(i,j-1)}(-1)^{j+k}
 \binom{j-1}{k}\binom{i-1}{k-1}\binom{N-i}{j-k}
 \qquad(1\le i\le n,\ 2\le j\le N),
\end{equation}
with zeros elsewhere. In the convention of \cite[Figs.~10 and~11]{BMNS}, column $i$ gives the left-step lag and row $j$ the height lag. Including the initial condition, the recurrence reads
\begin{equation}\label{unref}
 \sum_{j=0}^{N}\sum_{i=0}^{n}C_{i,j}A(m-j,w-i)=\ind_{m=w=0}\qquad(m,w\ge0).
\end{equation}
The general display in \cite[p.~20]{BMNS} instead puts the height lag first and subtracts a sum including $(0,0)$ from the current term. To write~\eqref{unref} in that form for $m>0$, the coefficient of $A(m-j,w-i)$ in the subtracted sum must be $\ind_{i=j=0}-C_{i,j}$. Thus the origin has coefficient zero in that sum, whereas the current term occurs once in~\eqref{unref}. For $n=1,2,3$ this gives \cite[eqs.~(6), (9), (13)]{BMNS}; for instance $D_1(z,q,1)=1-2z+(1-q)z^2$.

\begin{corollary}\label{seven}
The seven families of \cite[\S4.1]{BMNS} hold on the following ranges. The last three extend the printed ranges $3\le j\le n$, $2\le i\le n-1$ and $2\le i\le n-1$, respectively, to include the intersections.
\[
\renewcommand{\arraystretch}{1.32}
\begin{array}{c@{\qquad}l@{\qquad}l}
\text{Entry}&\text{Value}&\text{Range}\\ \hline
 C_{0,j}&(-1)^j\binom Nj&0\le j\le N\\
 C_{i,N}&(-1)^{N+i}\binom ni&0\le i\le n\\
 C_{n,j}&-\binom{n-1}{j-2}&2\le j\le N\\
 C_{i,2}&-(N-i)&1\le i\le n\\
 C_{1,j}&(-1)^{j+1}n\binom{n-1}{j-2}&2\le j\le N\\
 C_{i,3}&(N-i)(N-2i)&n\ge2,\ 1\le i\le n\\
 C_{i,n}&(-1)^{n-i}(N-2i)\binom ni&0\le i\le n
\end{array}
\]
\end{corollary}
\begin{proof}
The first row is immediate. A block of length $N$ has only unit gaps, forcing $k=i$. For $i=n$ there is no room for an unselected gap, so $k=j-1$. For $j=2$ or $i=1$ only $k=1$ contributes; in the latter case use $(j-1)\binom n{j-1}=n\binom{n-1}{j-2}$. For $j=3$ the two terms give
\[
 2\binom{N-i}{2}-(i-1)(N-i)=(N-i)(N-2i).
\]
A block of length $n$ omits one letter from $n,n-1,\ldots,0$. Omitting either endpoint leaves only unit gaps. Omitting any of the $n-1$ internal letters merges two adjacent unit gaps into one gap of size two. Since $1-q^2=(1-q)(1+q)$, this gives
\[
 [z^n]D_n(z,q,1)=(-1)^n(1-q)^{n-1}\bigl(N+(n-1)q\bigr).
\]
The coefficient of $q^i$, apart from its sign factor $(-1)^{n-i}$, is
\[
 N\binom{n-1}{i}-(n-1)\binom{n-1}{i-1}=(N-2i)\binom ni.\qedhere
\]
\end{proof}

\section{Support and minimal orders}
Apart from $(w,h)=(0,0)$, which occurs at every height, the precise support is
\begin{equation}\label{support}
 a_n(m,w,h)>0\quad\Longleftrightarrow\quad
 1\le h\le w\le nh,\qquad m\ge h+\lceil w/n\rceil.
\end{equation}
Indeed, the $h$ descents form, say, $r$ maximal chains of consecutive descents. They occupy $h+r$ letters and each chain drops by at most $n$. Conversely, take $r=\lceil w/n\rceil$ and write $w$ as a sum of $r$ positive integers at most $n$. Since $r\le h\le w$, repeated splitting gives $h$ positive parts in these $r$ groups. Start each group at $n$ and descend by its parts in turn. The return to $n$ between groups is a rise. Repeat the last letter to reach length $m$. Consequently $A(m,w)>0$ precisely for $0\le w\le n\lfloor m/2\rfloor$: for $w>0$ choose $h=\lceil w/n\rceil$.

Represent a homogeneous linear relation with constant rational coefficients and finitely many nonnegative lags by a nonzero polynomial $R\in\Q[z,q,u]$. Its left side at $(m,w,h)$ is $[z^mq^wu^h]RF_n$, and its orders are the degrees of $R$ in the respective variables. The same $R$ applies to every column $(w,h)$; only the starting height $M(w,h)$ may vary with the column.

\begin{theorem}\label{minimal}
The relation holds for all sufficiently large $m$ in each fixed column $(w,h)$, $w,h\ge0$, if and only if $D_n\mid R$ in $\Q[z,q,u]$. The minimum orders in height, left steps and runs are $N,n,n$, attained simultaneously. For $A$ the corresponding divisor is $D_n(z,q,1)$ and the minimum orders are $N,n$.
\end{theorem}
\begin{proof}
The extreme coefficients from Theorem~\ref{coeff} are
\begin{equation}\label{lead}
 [z^N]D_n=(-1)^N(1-uq)^n,\quad
 [q^n]D_n=-uz^2(1+uz)^{n-1},\quad [u^n]D_n=-q^nz^N.
\end{equation}
Indeed $j=N$ forces unit gaps, $i=n$ forces $k=j-1$, and $k=n$ forces both $i=n$ and $j=N$.

Put $S=RF_n$. Eventual vanishing in each column need not by itself give a common cutoff. For any $L\ge1$, reduce $R=D_nS$ modulo $q^L$. Since $h\le w$ on the support of $F_n$, only powers of $u$ up to $L-1+\deg_u R$ can survive in $S$ modulo $q^L$. Thus the column hypothesis makes this reduction a polynomial in $z$. In $(\Q[q,u]/(q^L))[z]$ the leading coefficient of $D_n$ is a unit by~\eqref{lead}: $uq$ is nilpotent. Multiplication by $D_n$ therefore raises the $z$-degree of every nonzero polynomial by exactly $N$, even over this ring. It follows that $S$ modulo $q^L$ has no terms of $z$-degree greater than $\deg_z R-N$, uniformly in $L$. Each coefficient of $S$ in $z$ is a polynomial in $q,u$, so vanishing modulo every $q^L$ implies vanishing. Hence $S$ is a polynomial and $D_n\mid R$.

Conversely, a polynomial quotient $R/D_n$ equals $RF_n$, so all sufficiently high rows vanish. At $u=1$ reduction modulo $q^L$ already leaves finitely many columns and the same leading coefficient argument applies. The degree bounds now follow from~\eqref{lead} and additivity of each degree under multiplication of nonzero polynomials over $\Q$. The denominators attain them.
\end{proof}

For $A$ the conclusion is unchanged if the relation is required only inside the triangle of nonzero entries: every fixed $w$ eventually lies inside it. For the refined table the theorem concerns all columns with the stated zero extension. Specialization can lower the order: $P_m(1,1)=N^m$ has order one.

Uniqueness requires normalization. If $R(0,q,u)=1$ and the relation holds from $m=1$ in every column, then $RF_n=1$, so $R=D_n$. Under the same normalization, eventual validity and $\deg_z R=N$ suffice as well: the quotient is independent of $z$ and equals $1$ at $z=0$. If only the scalar constant term is fixed to be $1$, imposing all three minimum degree bounds forces the quotient to be constant, hence $1$. Without order bounds, $(1+z)D_n$ is another eventual relation. The same arguments apply after suppressing the runs.

\section{Counting a single column}
For $h\ge1$ let $\mathcal E$ consist of the ordered lists of descent endpoints $(s_\ell,t_\ell)_{\ell=1}^h$ satisfying
\[
 0\le t_\ell<s_\ell\le n,\qquad
 \sum_{\ell=1}^h(s_\ell-t_\ell)=w,\qquad
 t_\ell\le s_{\ell+1}\quad(\ell<h).
\]
For $E\in\mathcal E$ put $p(E)=\#\{1\le\ell<h:t_\ell<s_{\ell+1}\}$.
\begin{proposition}\label{endpoints}
For $h\ge1$ we have the nonnegative sum
\begin{equation}\label{positive}
 a_n(m,w,h)=\sum_{E\in\mathcal E}\binom{n+w+m-1-p(E)}{n+w+h}.
\end{equation}
The least eventual constant-coefficient order in height for a fixed nonzero column is $n+w+h+1$ for $a_n$ and $n+2w+1$ for $A$.
\end{proposition}
\begin{proof}
Cut at every descent to obtain $h+1$ nonempty weakly increasing words. Their letter multiplicities determine them. The first ends at $s_1$ and the last starts at $t_h$, giving length series $z/(1-z)^{s_1+1}$ and $z/(1-z)^{n-t_h+1}$. A middle word from $t_\ell$ to $s_{\ell+1}$ has $g+1$ available letters, where $g=s_{\ell+1}-t_\ell$. Both endpoints must occur, but if equal they require only one occurrence. The factor is $z^{1+\ind_{g>0}}/(1-z)^{g+1}$. Multiplication and summation give
\[
 \sum_{m\ge0}a_n(m,w,h)z^m=
 \frac{\sum_{E\in\mathcal E}z^{h+1+p(E)}}{(1-z)^{n+w+h+1}},
\]
which proves~\eqref{positive}. For a nonzero column the numerator is positive at $1$. The column $(0,0)$ has series $(1-z)^{-N}$. In the sum over $h$ at fixed $w$, the attainable value $h=w$ alone gives the largest pole order. A univariate recurrence holds eventually precisely when multiplication by its polynomial leaves a polynomial, so the entire pole must be cancelled and its order suffices.
\end{proof}

For $1\le w\le n$ there are $N-w$ choices for one descent, giving
$a_n(m,w,1)=(N-w)\binom{n+w+m-1}{n+w+1}$. For $n=1$ every descent is $1$ to $0$, so $h=w$ and $p=w-1$ when $w>0$, giving $A(m,w)=\binom{m+1}{2w+1}$ also for $w=0$. Compare \cite[Corollary 2.3 and Remark 2.7]{BMNS} for $w=1$ and $n=1$, respectively.

\section{A determinant check and earlier formulas}
An independent derivation starts with the matrix $T$ indexed by $0,\ldots,n$, where $T_{ab}=1$ for $a\le b$ and $T_{ab}=uq^{a-b}$ for $a>b$. With $e$ the column of ones, words of length $m\ge1$ have total weight $e^{\mathsf T}T^{m-1}e$. The rank-one determinant identity gives
\[
 F_n=1+ze^{\mathsf T}(I-zT)^{-1}e
 =\frac{\det(I-zT+zee^{\mathsf T})}{\det(I-zT)}=\frac1{\det(I-zT)},
\]
since $T-ee^{\mathsf T}$ is strictly lower triangular. Put $a=1-z$, $b=1+uz$, $c=1-z+uz$ and let $L$ have ones on the first subdiagonal and zeros elsewhere. The determinant-preserving product $(I-qL)(I-zT)(I-L^{\mathsf T})$ is tridiagonal: the row differences cancel the geometric tail and the column differences cancel the constant tail. Its diagonal is $a,a+bq,\ldots,a+bq$, its superdiagonal $-1$ and its subdiagonal $-qc$. Expansion along the last row gives
\begin{equation}\label{width}
 D_{-1}=1,\qquad D_0=a,\qquad D_n=(a+bq)D_{n-1}-qcD_{n-2}\quad(n\ge1),
\end{equation}
where $D_{-1}$ denotes the empty determinant. Since $c=ab+uz^2$, marking matrix size by $x$ gives
\[
 \sum_{d\ge0}D_{d-1}x^d
 =\frac{1-bqx}{(1-ax)(1-bqx)+uqz^2x^2}
 =\sum_{r\ge0}\frac{(-uqz^2x^2)^r}{(1-ax)^{r+1}(1-bqx)^r}.
\]
For $r>0$, the powers of $x$ needed from the two inverse factors for $x^Nq^i$ are $N-i-r$ and $i-r$, respectively. Thus
\begin{equation}\label{double}
 D_n=a^N+\sum_{i=1}^n q^i\sum_{r=1}^{\min(i,N-i)}
 \binom{N-i}{r}\binom{i-1}{r-1}(-uz^2)^r a^{N-i-r} b^{i-r}.
\end{equation}
For $u^kz^j$ choose $k-r$ copies of $uz$ from the last power and $j-k-r$ copies of $-z$ from the preceding one. Combining the binomial coefficients gives
\[
 (-1)^{j+k}\binom{i-1}{k-1}\binom{N-i}{j-k}
 \sum_{r\ge1}\binom{k-1}{r-1}\binom{j-k}{r}.
\]
Vandermonde's identity reduces the sum to $\binom{j-1}{k}$, recovering~\eqref{prod} without marked blocks.

\paragraph{Descent variation and strip walks.}
The sum of descent sizes $w$ is the descent variation. Adding one to each letter identifies $F_n(z,q,1)$ with $D_N(1,z,q)$ of Archibald, Knopfmacher and Mansour~\cite[\S4, Lemma 4.1]{AKM}. Their $D$ counts compositions, not denominators; bounded parts permit setting the size variable to $1$ at each fixed length. Their correction $q^{i-j}-1$ is the one above at $u=1$; their Theorem 4.2 concerns unbounded parts. Brennan and Knopfmacher~\cite{BK} study the same statistic on an infinite alphabet with geometric probabilities. Interchanging coordinates gives a north-east-south walk crossing a strip of height $n$, with $m$ east steps and $n+2w$ vertical steps. Thus in Bousquet-M\'elou's notation~\cite[eq.~(12)]{BM},
\[
 T_{n,n}(z,t,z,t)=t^n F_n(z,t^2,1),
\]
and the denominator recurrence there is~\eqref{width} at $u=1$, $q=t^2$.

\paragraph{Two connections with rise enumerators.}
LoBue Tiefenbruck and Remmel~\cite[\S4, pp.~398--400]{TR} weight a rise of size $d$ by $x_d$ in words without equal neighbors. Replace each letter $x$ by $N-x$ and contract each constant run to one letter. Each contracted letter can be repeated any positive number of times, so, including the empty word,
\[
 F_n(z,q,u)=\CNR^{(N)}\!\left(uq,uq^2,\ldots,uq^n,\frac{z}{1-z}\right).
\]
Indeed, at $x_d=uq^d$ and $t=z/(1-z)$, the matrix of \cite[Theorem 3, eq.~(31)]{TR} satisfies
\[
 -(1-z)M^{(N)}=(I-zT)^{\mathsf T},\qquad
 \det M^{(N)}=(-1)^N(1+t)^N D_n.
\]
The factor multiplying $D_n$ is precisely the numerator in their formula.

A different substitution recovers the double sum~\eqref{double}. In the unit-rise specialization $x_1=q$, $x_d=0$ for $d\ge2$ of \cite[Theorem 4, eq.~(33), p.~404]{TR}, write $N$ for their $k$, put $i=N-\ell$, $r=s$, and denote the combinations $qt,t$ by independent variables $X,Y$. Multiplying their determinant by $(-1)^N$ gives
\[
 H_N(X,Y)=1+\sum_{i=1}^n X^i\sum_{r=1}^{\min(i,N-i)}
 (-Y)^r\binom{N-i}{r}\binom{i-1}{r-1}.
\]
To verify the substitution directly, note that the matrix for $H_N$ has diagonal $1$, superdiagonal $-X$, all entries below the diagonal $-Y$ and zeros elsewhere. Subtract the preceding row from each row except the first, working upwards from the bottom. The resulting tridiagonal determinant satisfies
\[
 H_0=H_1=1,\qquad H_N=(1+X)H_{N-1}-X(1+Y)H_{N-2}\quad(N\ge2).
\]
Since $ab+uz^2=c$, comparison of initial values and recurrences with~\eqref{width} yields
\[
 D_n=a^N H_N\!\left(\frac{qb}{a},\frac{uz^2}{ab}\right).
\]
This algebraic substitution gives~\eqref{double}; it does not restrict left runs to unit length. We claim no novelty for the joint statistic, the marking method, the generating function or an equivalent double sum. Formula~\eqref{prod} isolates the three lags directly, and summing it gives the requested table~\eqref{plain}. Theorem~\ref{minimal} characterizes all eventual relations in the stated class.

\newpage
\section{Verification and methodology}
In \texttt{anc/}, run \texttt{python -B verify\_walks.py} with Python 3.8 or later and assertions enabled. The companion uses only the standard library and exact integer and rational arithmetic. Its keys $(j,i,k)$ list powers of $(z,q,u)$, in contrast to the subscript order of $C_{i,j,k}$.

For $0\le n\le40$ it compares every coefficient from~\eqref{prod}, the width recurrence~\eqref{width} and the expanded sum~\eqref{double}, using $n=0$ only as a boundary check. For $1\le n\le40$ it checks the seven families and extreme terms, and at widths $1,2,3$ compares with the three published recurrences. At each width $1$ through $15$ it evaluates the unit-rise determinant recurrence after substitution at
\[
 (z,q,u)\in\{(2,3,1),(-2,3,2),(3,-1,-2),(2,0,1),(0,1,1),(2,1,1)\},
\]
for 90 rational comparisons.

For $1\le n\le12$ and $0\le m\le14$ a last-letter transfer computes 180 rows independently of~\eqref{rec}. Start with the empty word in state $0$. Appending $b$ in state $a$ changes the state to $b$ and adds $(\max(a-b,0),\ind_{a>b})$ to $(w,h)$. Summing over final states gives the row. The script checks the full convolution $D_nF_n=1$, including zero coefficients, as well as initial rows, support, row sums, no descents, one run and the binary case.

For $1\le n\le5$ it also enumerates descent endpoints through $m=8$ (45 rows). Through $m=6$ it expands words without equal neighbors, weighting length $\ell>0$ by $\binom{m-1}{\ell-1}$ (35 rows). A separate search of the same 35 grids tracks visited vertices and counts a run whenever a left step follows a non-left step, without encoding walks as words. Both comparisons include $m=0$. These finite checks test the formulas and indexing; the proofs do not depend on them.

\paragraph{AI disclosure.}
OpenAI Codex (GPT-5 family) was used extensively for mathematical development, proof writing, literature checks, programming, computation and preparation of the English text. OpenAI ChatGPT (6.3 Astra) was also used. The manuscript has not undergone human review. The automated checks do not constitute formal proof verification or establish priority.

\end{document}